\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\Ht}{\widetilde H}
\newcommand{\vb}{\operatorname{vb}_1}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}[1]{\langle #1\rangle}

\title[Virtual first Betti numbers of soluble groups]{A finitely presented soluble group\\ with infinite virtual first Betti number}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We construct a finitely presented soluble group $G$, of derived length at most five, that has subgroups of finite index with arbitrarily large first Betti number. No subgroup of $G$ maps onto a nonabelian free group. This answers both parts of Problem 19.17 of the Kourovka Notebook, posed by J.~O.~Button, and disproves a conjecture of Bridson and Kochloukova. The main theorem has been checked in Lean~4. The proof was found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

The \emph{virtual first Betti number} of a finitely generated group $G$ is
\[
 \vb(G)=\sup\{\dim_\Q H_1(S;\Q) : S\le G \text{ of finite index}\}.
\]
Here $\dim_\Q H_1(S;\Q)$ is the largest $n$ such that $S$ maps onto $\Z^n$. A group is \emph{large} if some subgroup of finite index maps onto a nonabelian free group. A large group has infinite virtual first Betti number. The wreath product $\Z\wr\Z$ shows that the converse fails for finitely generated groups; see \cite{But10,BK15}.

Problem 19.17 of the Kourovka Notebook~\cite{Kou}, posed by J.~O.~Button and marked there as well known, asks about finitely presented groups:
\begin{quote}
Suppose that $G$ is a finitely presented group such that the set of first Betti numbers over all the finite index subgroups of $G$ is unbounded above. [\dots]\\
a) Must $G$ have a finite index subgroup with a surjective homomorphism to a non-abelian free group?\\
b) Can $G$ even be soluble?
\end{quote}
We prove the following.

\begin{theorem}\label{thm:main}
There is a finitely presented soluble group $G$, of derived length at most five, such that for every $m\ge1$ some subgroup of finite index in $G$ maps onto $\Z^{2^{4m+1}}$.
\end{theorem}

Subgroups and quotients of soluble groups are soluble, and nonabelian free groups are not. Hence $G$ contains no nonabelian free group, and no subgroup of $G$ maps onto one. In particular, $G$ is not large, and we obtain the following.

\begin{corollary}\label{cor:answers}
The answer to Problem 19.17(a) is no, and the answer to Problem 19.17(b) is yes. The group $G$ of Theorem~\ref{thm:main} answers both parts.
\end{corollary}

Button asked the same question in an earlier problem list \cite[Question~13]{But10}: if a finitely presented group has infinite virtual first Betti number, must it be large, must it contain a nonabelian free group, and must it fail to be virtually soluble? The group $G$ shows that all three answers are no.

Bridson and Kochloukova~\cite{BK15} proved that $\vb(G)$ is finite if $G$ is finitely presented and nilpotent-by-abelian-by-finite. As they note, this includes all soluble groups of type $\mathrm{FP}_\infty$, for which stronger results were already known. They conjectured that $\vb(G)$ is finite for every finitely presented soluble group $G$. Theorem~\ref{thm:main} disproves this conjecture. By their results, the group $G$ is neither nilpotent-by-abelian-by-finite nor of type $\mathrm{FP}_\infty$.

For part~(a), Button~\cite[notes to Question~14]{But10} proved largeness if the subgroups witnessing $\vb(G)=\infty$ all contain the kernel of a fixed epimorphism $G\to\Z$. Koberda~\cite[Theorem~1.1]{Kob14} characterized largeness by unbounded first Betti numbers in finite abelian covers of a fixed finite cover. He states that the converse to largeness implying $\vb(G)=\infty$ fails in general but gives no finitely presented counterexample. Cornulier~\cite[Corollaries~1.11--1.12, Remark~1.13]{Cor14} recorded (a) as open and showed that passing from $L$ to a finitely presented wreath product $B\wr_{L/K}L$ with $[L:K]=\infty$ changes neither largeness nor finiteness of $\vb$. For part~(b), Mirzaii and Mokari~\cite[Corollary~5.9]{MM16} proved $\vb(G)<\infty$ if $N\triangleleft G$ is nilpotent, $G/N$ is nilpotent of class at most two and $G/N'$ is of type $\mathrm{FP}_3$. None of these results answers either part in general.

\subsection*{Outline}
Let $X$ be the dual of a certain countable $\F_2$-vector space $V$, on which $\Z^4$ acts. We start from the group $H$ generated by the shifts from $\Z^4$, by sign changes given by sums $q\colon X\to\F_2$ of products of two evaluation functions, and by the locally constant functions $X\to\F_3$. The sign change given by $q$ multiplies the value of a function at $\lambda\in X$ by $(-1)^{q(\lambda)}$. We then add one generator $z$. The group acts on lattices whose coordinates are indexed by finite subsets of $X$ of arbitrarily large size. In such an action, a function multiplies each coordinate by a power of a cube root of unity, and $z$ acts as the translation by the constant vector $1$. Commutators of $z$ with functions that are nonzero at a single point of the finite subset give independent translations in the different coordinates, so the ranks of the translation lattices are unbounded.

There are two difficulties. The first is to present $H$ by finitely many relators. This is done in Sections~\ref{sec:Q} and~\ref{sec:H} by an induction on pairs of points of $\Z^4$, ordered lexicographically by their absolute coordinate differences sorted in nonincreasing order. It extends a device that goes back to Baumslag~\cite{Bau72}, in which finitely many commutators and an action of commuting shifts force infinitely many commutators to vanish. The second is to add $z$ with finitely many relators so that the \emph{presented} group is soluble. This is done in Section~\ref{sec:G}, where the normal closure of $z$ is shown to be nilpotent of class at most two. The actions on lattices are used only in Section~\ref{sec:betti}, for the lower bound on the Betti numbers.

\subsection*{Conventions}
We write $x^y=y^{-1}xy$ and $[x,y]=x^{-1}y^{-1}xy$. If a group $K$ acts on a group $N$ on the right, then $N\rtimes K$ is the semidirect product in which $k^{-1}nk=n^k$. An abelian group that is written additively keeps its additive notation when it is regarded as a subgroup of a larger group. Thus, if $f,g$ lie in such a subgroup, then $x^{f+g}=(x^f)^g=(x^g)^f$.

\section{Shifts, signs and rotations}\label{sec:groups}

Over $\F_2$ let
\[
 (p_1,p_2,p_3,p_4)=(t,\ t+1,\ t^2+t+1,\ t^3+t+1),\qquad P=p_1p_2p_3p_4,\qquad R=\F_2[t,P^{-1}],
\]
and let $V$ be the additive group of $R$. For $n\in\Z^4$ write $p^n=\prod_i p_i^{n_i}\in R$. Let $T\cong\Z^4$ be the free abelian group with basis $s_1,\dots,s_4$, written multiplicatively, and write $s(n)=\prod_i s_i^{n_i}$. The group $T$ acts on $V$ by $v^{s(n)}=p^nv$. The elements $p^n$ span $V$ over $\F_2$, because $t^j/P^k$ is of this form for all $j,k\ge0$.

Let $X=\Hom_{\F_2}(V,\F_2)$ with the topology of pointwise convergence. It is a closed subspace of $\F_2^V$, so it is compact. For $v\in V$ let $\ell_v\colon X\to\F_2$ be the evaluation $\ell_v(\lambda)=\lambda(v)$. Then $\ell_{v+w}=\ell_v+\ell_w$. Let $T$ act on functions on $X$ by $f^{s(n)}(\lambda)=f(\lambda\circ p^n)$, where $\lambda\circ p^n$ is the functional $v\mapsto\lambda(p^nv)$. Then $\ell_v^{\,s(n)}=\ell_{p^nv}$. Define additive groups
\[
 U=\operatorname{span}_{\F_2}\{\ell_v\ell_w : v,w\in V\},\qquad
 B=\{f\colon X\to\F_3 \text{ locally constant}\},
\]
where products of functions are taken pointwise. Since $\ell_v^2=\ell_v$, the group $U$ contains all $\ell_v$. For $q\in U$ let $\chi_q=(-1)^q\in B$, so that $\chi_{q+q'}=\chi_q\chi_{q'}$. The group $T$ acts on $U$ and on $B$, and $U$ acts on $B$ by $f^q=\chi_qf$. As $(\chi_qf)^{s(n)}=\chi_{q^{s(n)}}f^{s(n)}$, these actions define the groups
\[
 Q=U\rtimes T,\qquad H=B\rtimes Q .
\]
The group $Q$ is metabelian, and $H$ is soluble of derived length at most three.

For a finite-dimensional subspace $W$ of $V$, let $U_W$ be the span of the products $\ell_v\ell_w$ with $v,w\in W$, and let $B_W\subset B$ be the set of functions that factor through the restriction map $X\to W^*=\Hom(W,\F_2)$. This map is surjective.

\begin{lemma}\label{lem:chars}
The functions $\chi_{\ell_v}$ with $v\in W$ form a basis of $B_W$ over $\F_3$. We have $B=\bigcup_WB_W$, and the functions $\chi_{\ell_v}$ with $v\in V$ form a basis of $B$.
\end{lemma}

\begin{proof}
The functions $\chi_{\ell_v}$ with $v\in W$ are the $|W|$ distinct characters of the finite group $W^*$ with values $\pm1$. They are linearly independent over $\F_3$, because $|W^*|$ is a power of $2$ and hence invertible in $\F_3$. Since $\dim B_W=|W^*|=|W|$, they form a basis. A locally constant function on the compact space $X$ depends on finitely many of the coordinates $\lambda(v)$, so it lies in some $B_W$.
\end{proof}

Let $\beta\in B$ be the constant function $1$. Since $\beta^{\ell_v}=\chi_{\ell_v}$, the group $H$ is generated by $Q$ and $\beta$.

\section{A finite presentation of \texorpdfstring{$Q$}{Q}}\label{sec:Q}

\subsection{The module \texorpdfstring{$U$}{U}}
Let $S=\F_2[T]$. We write $a,b,c,d$ for the elements $s_1,s_2,s_3,s_4$ of $S$, so that $S=\F_2[a^{\pm1},b^{\pm1},c^{\pm1},d^{\pm1}]$. The tensor square of $V$ with the diagonal action of $T$ is
\[
 V\otimes_{\F_2}V=\cR:=\F_2[x,y,(P(x)P(y))^{-1}],\qquad x=t\otimes1,\quad y=1\otimes t,
\]
on which $S$ acts through the ring homomorphism
\[
 S\to\cR,\qquad (a,b,c,d)\mapsto\bigl(p_i(x)p_i(y)\bigr)_{i=1}^4 .
\]
Let $\cA$ be the image of $S$ in $\cR$. We use the letters $a,b,c,d$ also for their images in $\cA$. In $\cA$ we have $a=xy$ and $1+a+b=x+y$. Put
\begin{align*}
 F_{abc}&=1+a+b+c+a^2+ab+b^2,\\
 F_{abd}&=1+a+d+ab+b^2+a^3+a^2b+b^3 .
\end{align*}

\begin{lemma}\label{lem:module}
\begin{enumerate}
\item[(i)] The kernel of $S\to\cA$ is generated by $F_{abc}$ and $F_{abd}$.
\item[(ii)] We have $\cR=\cA\oplus\cA x$.
\item[(iii)] Let $u_0=\ell_1$ and $u_1=\ell_t\ell_1$. As an $S$-module, $U$ is generated by $u_0,u_1$ with the defining relations $F_{abc}u_i=F_{abd}u_i=0$ for $i=0,1$ and $(1+a+b)u_0=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $s=x+y$. Expanding the products $p_i(x)p_i(y)$ over $\F_2$ gives
\[
 c=a^2+as+s^2+a+s+1,\qquad d=a^3+as^2+s^3+as+a+s+1 .
\]
Substituting $s=1+a+b$ turns these equations into $F_{abc}=0$ and $F_{abd}=0$. So both polynomials are in the kernel. Modulo $F_{abc}$ and $F_{abd}$, the variables $c$ and $d$ are polynomials in $a,b$, and $S/(F_{abc},F_{abd})$ is the localization of $\F_2[a,b]$ at $a,b$ and these two polynomials. The elements $xy$ and $x+y$ of $\F_2[x,y]$ are algebraically independent, hence so are the images of $a$ and $b$. Therefore this localization embeds in $\cR$.

(ii) We have $y=(1+a+b)+x$ and $x^2+(1+a+b)x+a=0$, and $(P(x)P(y))^{-1}=(abcd)^{-1}\in\cA$. Hence $\cR=\cA+\cA x$. Let $\sigma$ be the automorphism of $\cR$ that interchanges $x$ and $y$. It fixes $\cA$ pointwise. If $r+ux=0$ with $r,u\in\cA$, then $r+uy=0$ as well, so $u(x+y)=0$. As $\cR$ is a domain, $u=0$ and $r=0$.

(iii) The map $\cR=V\otimes V\to U$ with $v\otimes w\mapsto\ell_v\ell_w$ is a surjective homomorphism of $S$-modules. We claim that its kernel is $(1+\sigma)\cR$. It clearly contains $(1+\sigma)\cR$. Let $v_1,\dots,v_k$ be linearly independent in $V$. Modulo $(1+\sigma)\cR$, every element of the span of the $v_i\otimes v_j$ is a combination of those with $i\le j$. Their images are the functions $\ell_{v_i}$ and $\ell_{v_i}\ell_{v_j}$ with $i<j$. These are distinct square-free monomials in independent coordinates of $X$, so they are linearly independent. This proves the claim. By (ii), $(1+\sigma)(r+ux)=u(x+y)=u(1+a+b)$ for $r,u\in\cA$, so $(1+\sigma)\cR=(1+a+b)\cA\subset\cA$. Hence
\[
 U\cong\cA/(1+a+b)\cA\,\oplus\,\cA ,
\]
where the two summands are generated by the images $u_0,u_1$ of $1$ and $x$. The assertion follows from (i).
\end{proof}

\subsection{Four relations}
We need one relation for each triple of the four shifts. Put
\begin{align*}
 F_{acd}&=1+a+d+a^2+c^2+cd+d^2+c^3+acd+a^4+a^3c+a^2c^2+a^3d+a^6,\\
 F_{bcd}&=1+d+b^2+bc+c^2+cd+d^2+c^3+bcd+b^4+b^2c^2+b^3d+b^5+b^6 .
\end{align*}

\begin{lemma}\label{lem:four}
Let $F$ be one of $F_{abc},F_{abd},F_{acd},F_{bcd}$.
\begin{enumerate}
\item[(i)] $F$ is zero in $\cA$. Hence $F$ annihilates $\cR$, $U$ and $V$.
\item[(ii)] $F$ has constant term $1$ and involves exactly three of the variables. All exponents in $F$ are between $0$ and $6$. For each variable in $F$, its highest power occurs in only one monomial of $F$, and this monomial is a pure power of that variable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $F_{abc}$ and $F_{abd}$ this is Lemma~\ref{lem:module}(i). Put
\[
 K_a=1+a+a^2+c,\quad N_a=1+a^2+ac+d,\qquad K_b=1+b+b^2+c,\quad N_b=b+b^3+c+d .
\]
In $\cA$ the relation $F_{abc}=0$ can be written as $b^2+(1+a)b+K_a=0$ and as $a^2+(1+b)a+K_b=0$. Using this and $F_{abd}=0$ we get $N_a=bK_a$ and $N_b=aK_b$ in $\cA$. Multiplying the first quadratic equation by $K_a^2$ and the second one by $K_b^2$, we get
\[
 N_j^2+(1+j)K_jN_j+K_j^3=0\qquad(j=a,b).
\]
The left-hand sides expand to $F_{acd}$ and $F_{bcd}$. So $F$ annihilates $\cR$ and its quotient $U$. It annihilates $V$ because $v\mapsto\ell_v$ is an injective homomorphism of $S$-modules $V\to U$.

(ii) This can be read off from the formulas. The highest powers are $a^2,b^2,c$ in $F_{abc}$; $a^3,b^3,d$ in $F_{abd}$; $a^6,c^3,d^2$ in $F_{acd}$; and $b^6,c^3,d^2$ in $F_{bcd}$.
\end{proof}

For $F\in S$ let $\supp F\subset\Z^4$ be the set of exponent vectors of the monomials of $F$, so that $F=\sum_{\alpha\in\supp F}s(\alpha)$.

\subsection{Descent on pairs of sites}
Let $\|n\|=\max_i|n_i|$ for $n\in\Z^4$. We call $g,h\in\Z^4$ \emph{near} if $\|h-g\|\le9$. The \emph{separation} of $g$ and $h$ is the sequence of the four numbers $|h_i-g_i|$ in nonincreasing order. Separations are compared lexicographically, which gives a well-ordering.

\begin{lemma}\label{lem:descent}
Let $g,h\in\Z^4$ be not near. After interchanging $g$ and $h$ if necessary, there are $F$ among the four polynomials of Lemma~\ref{lem:four} and $\alpha_*\in\supp F$ such that the set of sites
\[
 \Delta=\{g+\alpha-\alpha_* : \alpha\in\supp F,\ \alpha\ne\alpha_*\}
\]
has the following properties: the separation of $g'$ and $h$ is smaller than that of $g$ and $h$ for each $g'\in\Delta$, and any two elements of $\Delta$ are near.
\end{lemma}

\begin{proof}
The exponents in $F$ are between $0$ and $6$, so any two elements of $\Delta$ are near. Let $n=h-g$ and $M=\|n\|\ge10$. For $g'=g+\alpha-\alpha_*$ we have $h-g'=n-\alpha+\alpha_*$.

Suppose first that three coordinates of $n$ have the same sign and absolute value at least $4$. After interchanging $g$ and $h$ if necessary, they are positive. Let $F$ be the polynomial in the corresponding three variables and let $\alpha_*=0$. If $\alpha\in\supp F$ is not zero, then each coordinate of $n$ that changes when $\alpha$ is subtracted is at least $4$ and decreases by between $1$ and $6$. Hence its absolute value decreases, and so does the separation.

Suppose now that there are no such three coordinates. After interchanging $g$ and $h$ if necessary, $n_i=-M$ for some $i$. At most one of the other three coordinates is $\le-4$, so there are two other coordinates $j,k$ with $n_j,n_k\ge-3$. Let $F$ be the polynomial in the variables that correspond to $i,j,k$, and let $\alpha_*$ be the exponent vector of the highest pure power of the $i$th variable. Let $\alpha\in\supp F$ with $\alpha\neq\alpha_*$. By Lemma~\ref{lem:four}(ii), the $i$th coordinate of $n-\alpha+\alpha_*$ is between $-M+1$ and $-M+6$, so its absolute value is less than $M$. The $j$th and $k$th coordinates either do not change or decrease by between $1$ and $6$. In the second case they are between $-9$ and $M-1$, so their absolute values are less than $M$. The fourth coordinate does not change. Thus no coordinate has absolute value larger than $M$, and fewer coordinates than before have absolute value $M$. So the separation decreases.
\end{proof}

\subsection{The presentation}

\begin{proposition}\label{prop:Q}
The group $Q$ is presented by the generators $s_1,\dots,s_4,u_0,u_1$ and the following finite set of relators:
\begin{enumerate}
\item[(Q1)] $[s_i,s_j]$ for $1\le i<j\le4$, and $u_0^2$, $u_1^2$;
\item[(Q2)] $[u_i,u_j^{s(n)}]$ for $i,j\in\{0,1\}$ and $\|n\|\le9$;
\item[(Q3)] $\prod_{\alpha\in\supp F}u_i^{s(\alpha)}$, in some fixed order of the factors, for $i\in\{0,1\}$ and each of the four polynomials $F$ of Lemma~\ref{lem:four}, and $u_0\,u_0^{s_1}u_0^{s_2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
All these relators hold in $Q$. Let $\widetilde Q$ be the group that they present. We claim that $u_i^{s(g)}$ and $u_j^{s(h)}$ commute in $\widetilde Q$ for all $i,j$ and all $g,h\in\Z^4$. We use induction on the separation of $g$ and $h$. If $g$ and $h$ are near, the claim follows from (Q2) by conjugation. Otherwise, apply Lemma~\ref{lem:descent}. The claim is symmetric in the two elements, so we may assume that $g$ and $h$ need not be interchanged. Conjugating a relator from (Q3) by $s(g-\alpha_*)$ and solving for the factor with $\alpha=\alpha_*$, we can write $u_i^{s(g)}$ as a product of elements $u_i^{s(g')}$ with $g'\in\Delta$, in some order. No commutation is needed for this. All these elements commute with $u_j^{s(h)}$ by induction, and hence so does $u_i^{s(g)}$.

So the normal closure of $u_0,u_1$ in $\widetilde Q$ is an elementary abelian $2$-group, and it is an $S$-module generated by $u_0,u_1$. By (Q3) and Lemma~\ref{lem:module}(iii) it is a quotient of $U$. Therefore there is a homomorphism $Q=U\rtimes T\to\widetilde Q$ that fixes the generators, and it is inverse to the natural map $\widetilde Q\to Q$.
\end{proof}

\section{A finite presentation of \texorpdfstring{$H$}{H}}\label{sec:H}

In this section, for $v,w\in V$ we also write $v$ for the function $\ell_v\in U$, and $v\cdot w$ for the pointwise product $\ell_v\ell_w\in U$.

\subsection{Good subspaces}
Let $\Ht$ be a group with a homomorphism $Q\to\Ht$ and an element $\beta\in\Ht$ such that $\beta^3=1$ and $\beta$ commutes with the image of $T$. We write $\beta^q$ for the conjugate of $\beta$ by the image of $q\in U$. A finite-dimensional subspace $W$ of $V$ is called \emph{good} (in $\Ht$) if there is a homomorphism
\[
 m_W\colon B_W\to\Ht \quad\text{with}\quad m_W(\chi_q)=\beta^q \text{ for all } q\in U_W .
\]
By Lemma~\ref{lem:chars}, the $\chi_v$ with $v\in W$ form a basis of $B_W$, so $m_W$ is unique if it exists. It exists if and only if the elements $\beta^v$ with $v\in W$ commute and
\begin{equation}\label{eq:fourier}
 \beta^q=\prod_{v\in W}(\beta^v)^{c_v}\quad\text{for all } q\in U_W,\text{ where }\ \chi_q=\sum_{v\in W}c_v\chi_v,\ \ c_v\in\F_3 .
\end{equation}
For a given $W$ these are finitely many relations. For $\Ht=H$ with the inclusion $Q\to H$ and the constant function $\beta=1$, every $W$ is good and $m_W$ is the inclusion. We note three facts.
\begin{enumerate}
\item[(G1)] If $W$ is good, then $m_W(\chi_qf)=m_W(f)^q$ for $f\in B_W$ and $q\in U_W$. It suffices to check this for $f=\chi_v$ with $v\in W$, where both sides are $\beta^{v+q}$.
\item[(G2)] Subspaces of good subspaces are good, and $m_{W'}$ is the restriction of $m_W$ if $W'\subset W$.
\item[(G3)] If $W$ is good, then so is $p^nW$ for $n\in\Z^4$. This follows by conjugating with $s(n)$, which commutes with $\beta$.
\end{enumerate}

\begin{lemma}\label{lem:glue}
Let $\mathcal B$ be a basis of a finite-dimensional subspace $W$ of $V$ such that every subset of $\mathcal B$ with at most two elements spans a good subspace. Then $W$ is good.
\end{lemma}

\begin{proof}
We use induction on $|\mathcal B|$. There is nothing to prove if $|\mathcal B|\le2$. Let $|\mathcal B|\ge3$, choose $e\in\mathcal B$, and let $L$ be the span of $\mathcal B\smallsetminus\{e\}$. By induction $L$ is good. For $i\in\{0,1\}$ let $I_i\in B_{\spn e}$ be the indicator function of the set $\{e=i\}\subset X$ and let $b_i=m_{\spn e}(I_i)$. In $\F_3$ we have $I_i=-(1+(-1)^i\chi_e)$. Hence
\begin{equation}\label{eq:bi}
 b_0=(\beta\beta^e)^{-1},\qquad b_1=(\beta(\beta^e)^{-1})^{-1}.
\end{equation}
These two elements commute, their cubes are trivial, and
\begin{equation}\label{eq:e}
 \beta=b_0b_1,\qquad b_0^{\,e}=b_0,\qquad b_1^{\,e}=b_1^{-1}.
\end{equation}

\emph{Step 1. For all $v\in L$ we have}
\begin{equation}\label{eq:ev}
 b_0^{\,e\cdot v}=b_0,\qquad b_1^{\,e\cdot v}=b_1^{\,v}.
\end{equation}
Let first $v\in\mathcal B\smallsetminus\{e\}$. The span of $e$ and $v$ is good, and $\chi_{e\cdot v}I_0=I_0$ and $\chi_{e\cdot v}I_1=\chi_vI_1$. So \eqref{eq:ev} follows from (G1) and (G2). If \eqref{eq:ev} holds for $v$ and $w$, then it holds for $v+w$, because $e\cdot(v+w)=e\cdot v+e\cdot w$ and $U$ is abelian: we have $b_1^{\,e\cdot v+e\cdot w}=(b_1^{\,v})^{e\cdot w}=(b_1^{\,e\cdot w})^{v}=b_1^{\,v+w}$, and similarly for $b_0$.

\emph{Step 2. The groups $A_i=\spn{b_i^{\,v}:v\in L}$, $i=0,1$, commute with each other.} Let $v,w\in L$. By \eqref{eq:ev}, conjugation by $v+e\cdot v+e\cdot w\in U$ takes $b_0$ to $b_0^{\,v}$ and $b_1$ to $b_1^{\,2v+w}=b_1^{\,w}$. Since $b_0$ and $b_1$ commute, so do $b_0^{\,v}$ and $b_1^{\,w}$.

\emph{Step 3. The groups $A_0$ and $A_1$ are abelian.} Let $v,w\in L$. As $L$ is good, $\beta^v=b_0^{\,v}b_1^{\,v}$ and $\beta^w=b_0^{\,w}b_1^{\,w}$ commute. By Step~2,
\[
 C:=[b_0^{\,v},b_0^{\,w}]=[b_1^{\,v},b_1^{\,w}]^{-1}.
\]
Thus $C\in A_0\cap A_1$, so $C$ is central in $A_0A_1$, and $C^3=[(b_0^{\,v})^3,b_0^{\,w}]=1$. Conjugation by $e\cdot(v+w)$ fixes $b_0^{\,v}$ and $b_0^{\,w}$, and it interchanges $b_1^{\,v}$ and $b_1^{\,w}$, by \eqref{eq:ev}. Hence $C=[b_1^{\,w},b_1^{\,v}]^{-1}=C^{-1}$. So $C=1$.

\emph{Step 4. $W$ is good.} By Steps~2 and~3 the group $A_0A_1$ is abelian and generated by elements whose cubes are trivial. By \eqref{eq:e} it contains $\beta^{v}=b_0^{\,v}b_1^{\,v}$ and $\beta^{v+e}=b_0^{\,v}(b_1^{\,v})^{-1}$ for $v\in L$. So there is a homomorphism $m\colon B_W\to A_0A_1$ with $m(\chi_w)=\beta^w$ for all $w\in W$. Its restriction to $B_L$ is $m_L$. Moreover, $m(\chi_ef)=m(f)^e$ for all $f\in B_W$, since this holds for $f=\chi_w$, $w\in W$. Let $q\in U_L$. Since $L$ is good, $m(\chi_q)=\beta^q$, and therefore $m(\chi_e\chi_q)=m(\chi_q)^e=\beta^{q+e}$. Hence, by \eqref{eq:bi},
\[
 m(I_i\chi_q)=\bigl(\beta^q(\beta^{q+e})^{(-1)^i}\bigr)^{-1}=b_i^{\,q}\qquad(i=0,1).
\]
Expanding products of elements of $W=L\oplus\spn e$ and using $e\cdot e=e$, we see that every element of $U_W$ has the form $q'=q+e\cdot v+re$ with $q\in U_L$, $v\in L$ and $r\in\{0,1\}$. Since $\chi_{q'}=I_0\chi_q+(-1)^rI_1\chi_{q+v}$ and $q+v\in U_L$, we get
\[
 m(\chi_{q'})=b_0^{\,q}\,\bigl(b_1^{\,q+v}\bigr)^{(-1)^r}=b_0^{\,q'}b_1^{\,q'}=\beta^{q'}
\]
from \eqref{eq:e} and \eqref{eq:ev}. So $W$ is good.
\end{proof}

\subsection{The presentation}

\begin{proposition}\label{prop:H}
The group $H$ is presented by the generators and relators of $Q$ in Proposition~\ref{prop:Q}, one more generator $\beta$, the relators $\beta^3$ and $[\beta,s_i]$ for $1\le i\le4$, and the finitely many relators which say that the subspaces $W_n=\spn{1,p^n}$ of $V$ with $\|n\|\le9$ are good. (These are the relators $[\beta^v,\beta^w]$ for $v,w\in W_n$ and the relators given by \eqref{eq:fourier} for $W=W_n$, where the products are taken in a fixed order and each element of the finite group $U_{W_n}$ is represented by a fixed word in the generators of $Q$.)
\end{proposition}

\begin{proof}
The relators hold in $H$. Let $\Ht$ be the group that they present, and let $\pi\colon\Ht\to H$ be the natural map. We claim that $\spn{p^g,p^h}$ is good in $\Ht$ for all $g,h\in\Z^4$. We use induction on the separation of $g$ and $h$. If $g$ and $h$ are near, the claim holds by (G3). Otherwise, apply Lemma~\ref{lem:descent}, interchanging $g$ and $h$ if necessary. Since $F$ annihilates $V$, applying $F$ to $p^{g-\alpha_*}$ gives
\[
 p^g=\sum_{g'\in\Delta}p^{g'}.
\]
Let $\mathcal L$ be the set that consists of $p^h$ and the elements $p^{g'}$ with $g'\in\Delta$. Any two elements of $\mathcal L$ span a good subspace: for two elements $p^{g'}$ and $p^{g''}$ this holds because $g'$ and $g''$ are near, and for $p^{g'}$ and $p^h$ it holds by induction. Choose a basis of the span of $\mathcal L$ that is contained in $\mathcal L$. By Lemma~\ref{lem:glue} the span of $\mathcal L$ is good. It contains $p^g$ and $p^h$, so the claim follows from (G2).

Every finite-dimensional subspace of $V$ is contained in the span of finitely many elements $p^g$. We choose a basis of this span among these elements and apply Lemma~\ref{lem:glue} again. With (G2) we conclude that every finite-dimensional subspace $W$ of $V$ is good in $\Ht$. By (G2) and Lemma~\ref{lem:chars}, the maps $m_W$ combine to a homomorphism $m\colon B\to\Ht$. It satisfies $m(f^q)=m(f)^q$ for $f\in B$ and $q\in U$ by (G1), applied to a $W$ with $f\in B_W$ and $q\in U_W$. It satisfies $m(f^{s})=m(f)^{s}$ for $s\in T$, since this holds for $f=\chi_v$. So $m$ and the map $Q\to\Ht$ define a homomorphism $H=B\rtimes Q\to\Ht$. It maps $\beta$ to $\beta$ and fixes the generators of $Q$, so it is inverse to $\pi$.
\end{proof}

\section{The group \texorpdfstring{$G$}{G}}\label{sec:G}

For a clopen subset $A$ of $X$ let $1_A\in B$ be its indicator function, let $A^c=X\smallsetminus A$, and let $B(A)$ be the group of all $f\in B$ that vanish on $A^c$. Let
\[
 E=\{\lambda\in X:\lambda(1)=1\}.
\]
Let $G$ be the group generated by $H$ and one more element $z$, subject to the relations of $H$ and the relations
\begin{equation}\label{eq:G}
 [z,Q]=1,\qquad [z,z^\beta]=1,\qquad [d_{1_E},1_{E^c}]=1,\qquad [d_{1_{E^c}},1_E]=1,
\end{equation}
where we write
\[
 d_f=z^{-1}z^f\qquad(f\in B).
\]
For $[z,Q]=1$ it is enough that $z$ commutes with the six generators of $Q$. So $G$ is finitely presented with eight generators. The relations \eqref{eq:G} become trivial for $z=1$, so $H$ embeds in $G$ and is a retract of $G$.

\subsection{Disjoint supports}
For $f,g\in B$ and $q\in Q$ we have
\begin{equation}\label{eq:d}
 d_{f+g}=d_g\,(d_f)^g,\qquad (d_f)^q=d_{f^q}.
\end{equation}
The first equation follows from $z^{-1}z^{f+g}=z^{-1}z^g\cdot(z^{-1}z^f)^g$, and the second one from $z^q=z$.

\begin{lemma}\label{lem:disjoint}
If $f,g\in B$ have disjoint supports, then $[d_f,g]=1$ and
\begin{equation}\label{eq:sum}
 d_{f+g}=d_fd_g=d_gd_f .
\end{equation}
\end{lemma}

\begin{proof}
For fixed $f$, the elements $g\in B$ with $[d_f,g]=1$ form a subgroup of $B$. For fixed $g$, the elements $f\in B$ with $[d_f,g]=1$ also form a subgroup of $B$: if $f$ and $f'$ have this property, then $d_{f'+f}=d_f(d_{f'})^f$ commutes with $g$ because $g^f=g$, and $B$ has exponent $3$.

For a clopen subset $A$ of $X$ let $\mathcal P(A)$ be the statement that $[d_f,g]=1$ for all $f\in B(A)$ and $g\in B(A^c)$. We first prove $\mathcal P(E)$ and $\mathcal P(E^c)$. For $v,w\in V$ let
\[
 q=\ell_1\ell_v+\ell_w+\ell_1\ell_w\in U .
\]
This function is equal to $\ell_v$ on $E$ and to $\ell_w$ on $E^c$. Conjugating the last two relations in \eqref{eq:G} by $q$ and using \eqref{eq:d}, we get
\[
 [d_{1_E\chi_{\ell_v}},1_{E^c}\chi_{\ell_w}]=1,\qquad [d_{1_{E^c}\chi_{\ell_w}},1_E\chi_{\ell_v}]=1\qquad(v,w\in V).
\]
By Lemma~\ref{lem:chars}, the functions $1_E\chi_{\ell_v}$ span $B(E)$ and the functions $1_{E^c}\chi_{\ell_w}$ span $B(E^c)$. So $\mathcal P(E)$ and $\mathcal P(E^c)$ follow from the first paragraph.

Conjugating by $s(n)$, we get $\mathcal P(A)$ for all sets $A=\{\lambda:\lambda(p^n)=i\}$ with $n\in\Z^4$ and $i\in\{0,1\}$. Suppose that $\mathcal P(A)$ and $\mathcal P(A')$ hold. Then $\mathcal P(A\cap A')$ holds, because every $g\in B((A\cap A')^c)$ is the sum of an element of $B(A^c)$ and an element of $B(A'^c)$. Also $\mathcal P(A\cup A')$ holds, because every $f\in B(A\cup A')$ is the sum of an element of $B(A)$ and an element of $B(A')$. Since the elements $p^n$ span $V$, every clopen subset of $X$ is obtained from the sets $\{\lambda:\lambda(p^n)=i\}$ by finitely many intersections and unions. So $\mathcal P(A)$ holds for all clopen $A$.

If $f,g\in B$ have disjoint supports, we apply $\mathcal P(A)$ to the support $A$ of $f$ and get $[d_f,g]=1$. So $d_{f+g}=d_gd_f$ by \eqref{eq:d}. By symmetry $d_{f+g}=d_fd_g$.
\end{proof}

\subsection{Solubility}
Let $D=\spn{d_f:f\in B}\le G$.

\begin{lemma}\label{lem:class2}
The commutator subgroup $D'$ is central in $D$.
\end{lemma}

\begin{proof}
Conjugating $[z,z^\beta]=1$ by $\beta^{-1}$ gives $[z^{\beta^{-1}},z]=1$, and conjugating by $\beta$ gives $[z^\beta,z^{\beta^{-1}}]=1$, as $\beta^3=1$. So $z,z^\beta,z^{\beta^{-1}}$ commute. In additive notation $\beta^{-1}$ is the constant function $-\beta$, so
\begin{equation}\label{eq:dbeta}
 [d_\beta,d_{-\beta}]=1 .
\end{equation}

Let $X=A_1\sqcup\dots\sqcup A_k$ be a partition into clopen sets, and let $x_i=d_{1_{A_i}}$, $y_i=d_{-1_{A_i}}$ and $C_i=\spn{x_i,y_i}$. By \eqref{eq:sum}, $C_i$ and $C_j$ commute for $i\ne j$, and $d_\beta=x_1\cdots x_k$ and $d_{-\beta}=y_1\cdots y_k$. So \eqref{eq:dbeta} gives
\[
 \prod_{i=1}^k[x_i,y_i]=1 .
\]
Hence $[x_i,y_i]\in C_i$ is also contained in the product of the groups $C_j$ with $j\ne i$, so it commutes with $C_i$. It commutes with $C_j$ for $j\neq i$ as well. Thus the commutators of the generators $x_1,y_1,\dots,x_k,y_k$ of $C_1\cdots C_k$ are central in $C_1\cdots C_k$, and this group has class at most two.

Given finitely many elements of $D$, we write each of them in terms of the $d_f$ and choose a partition of $X$ into clopen sets on which all the functions $f$ that occur are constant. These functions have values in $\{0,1,-1\}$, so by \eqref{eq:sum} all the given elements are in $C_1\cdots C_k$. Therefore $[[d,d'],d'']=1$ for all $d,d',d''\in D$.
\end{proof}

\begin{proposition}\label{prop:soluble}
The group $N=\spn{D,z}$ is a normal subgroup of $G$ with $N'\le Z(N)$, and $G$ is soluble of derived length at most five.
\end{proposition}

\begin{proof}
By \eqref{eq:d} we have $(d_f)^g=d_g^{-1}d_{f+g}$ and $(d_f)^q=d_{f^q}$ for $f,g\in B$ and $q\in Q$, so $H$ normalizes $D$. We show that $z$ normalizes $D$ as well. For $v\in V$ let $\chi=\chi_{\ell_v}$. We claim that $D$ is generated by the elements
\[
 y=(d_{\chi})^g\qquad(v\in V,\ g\in B).
\]
Indeed, every $f\in B$ is a sum of functions $\chi_{\ell_v}$, with repetitions allowed, and $d_{\chi+g}=d_g(d_\chi)^g$, so the claim follows by induction on the number of summands. Next, $z$ commutes with $d_\beta=z^{-1}z^\beta$. As $\beta^{\ell_v}=\chi$ and $\ell_v\in Q$ commutes with $z$, conjugation by $\ell_v$ shows that $z$ commutes with $d_\chi$. Hence $z^g=zd_g$ commutes with $y=(d_\chi)^g$. This means that
\[
 y^z=d_g\,y\,d_g^{-1}\in yD' .
\]
It follows that $D^z\le D$, and that $u^z\in uD'$ for all $u\in D$. Since $D'$ is central in $D$, we get $[u,w]^z=[u,w]$ for $u,w\in D$, so $z$ centralizes $D'$. If $u\in D$ and $u^z=uk$ with $k\in D'$, then $(uk^{-1})^z=u$. So $D^z=D$.

Thus $D$ is normal in $N=\spn{D,z}$. The group $D/D'$ is abelian and $z$ acts trivially on it, so $N/D'$ is abelian and $N'\le D'$. As $D'$ is centralized by $D$ and by $z$, we have $N'\le D'\le Z(N)$. So $N$ is nilpotent of class at most two. It is normal in $G$, because $H$ normalizes $D$, $z^q=z$ for $q\in Q$, and $z^f=zd_f$ for $f\in B$. The quotient $G/N$ is a quotient of $H$, which has derived length at most three. So $G$ has derived length at most five.
\end{proof}

\section{Finite-index subgroups with large first Betti number}\label{sec:betti}

\begin{proposition}\label{prop:betti}
For every $m\ge1$ there is a subgroup of finite index in $G$ that maps onto $\Z^{2^{4m+1}}$.
\end{proposition}

\begin{proof}
Let $r=t^4+t+1$. This polynomial is irreducible over $\F_2$ and its degree is larger than the degrees of the $p_i$, so it is prime to $P$. Hence $R/r^mR\cong\F_2[t]/(r^m)$ has $2^{4m}$ elements. Let
\[
 Y=\{\lambda\in X:\lambda(r^mR)=0\}.
\]
This is the dual of $R/r^mR$, so $|Y|=2^{4m}$. For $n\in\Z^4$ the map $\lambda\mapsto\lambda\circ p^n$ permutes $Y$, because $p^n$ is a unit of $R$. The points of the finite set $Y$ are separated by finitely many of the functions $\ell_v$. So every function $Y\to\F_3$ is the restriction of an element of $B$.

Let $\omega$ be a primitive cube root of unity in $\mathbb C$ and let $\Lambda=\Z[\omega]$. Let $\Gamma$ be the group of affine transformations of the lattice $\Lambda^Y$ whose linear part belongs to the finite group $K$ generated by all permutations of the coordinates and by the maps that multiply one coordinate by $\omega$, or apply complex conjugation to one coordinate, and fix the other coordinates. Products in $\Gamma$ are composed from right to left. For $u\in\Lambda^Y$ and $\lambda\in Y$ define
\begin{align*}
 (S_nu)(\lambda)&=u(\lambda\circ p^{-n}) &&(n\in\Z^4),\\
 (C_qu)(\lambda)&=u(\lambda)\ \text{ if } q(\lambda)=0,\qquad (C_qu)(\lambda)=\overline{u(\lambda)}\ \text{ if } q(\lambda)=1 &&(q\in U),\\
 (R_fu)(\lambda)&=\omega^{f(\lambda)}u(\lambda) &&(f\in B),\\
 (Zu)(\lambda)&=u(\lambda)+1 .
\end{align*}
The maps $s(n)\mapsto S_n$, $q\mapsto C_q$ and $f\mapsto R_f$ are homomorphisms on $T$, $U$ and $B$. We have
\[
 S_n^{-1}C_qS_n=C_{q^{s(n)}},\qquad S_n^{-1}R_fS_n=R_{f^{s(n)}},\qquad C_q^{-1}R_fC_q=R_{\chi_qf}.
\]
The last equation holds because conjugation by complex conjugation inverts a rotation. So we obtain a homomorphism $\rho\colon H\to\Gamma$. We extend it to $G$ by $\rho(z)=Z$ and check the relations \eqref{eq:G}. The translation $Z$ by the constant vector $1$ commutes with all $S_n$ and $C_q$. The element $R_f^{-1}ZR_f$ is the translation by the vector $\omega^{-f}$. So $\rho(z)$ and $\rho(z)^{\rho(\beta)}$ commute, and $\rho(d_f)$ is the translation by the vector
\begin{equation}\label{eq:trans}
 \omega^{-f}-1 .
\end{equation}
This vector is zero outside the support of $f$. So $\rho(d_f)$ commutes with $R_g$ if $f$ and $g$ have disjoint supports. Hence \eqref{eq:G} holds and $\rho\colon G\to\Gamma$ is defined.

In the basis $1,\omega$ of $\Lambda$ the numbers $\omega-1$ and $\omega^2-1$ have the coordinates $(-1,1)$ and $(-2,-1)$. They generate a subgroup $\Lambda_0$ of index $3$ in $\Lambda$. For each $\lambda_0\in Y$ and each $\varepsilon\in\{-1,1\}$ we can choose $f\in B$ such that $f(\lambda_0)=\varepsilon$ and $f$ is zero on $Y\smallsetminus\{\lambda_0\}$. By \eqref{eq:trans}, $\rho(G)$ contains the translations by the vectors that have $\omega-1$ or $\omega^2-1$ at $\lambda_0$ and are zero at the other points. Therefore $\rho(G)$ contains the group $\Lambda_0^Y$ of translations. This group has index $3^{|Y|}|K|$ in $\Gamma$. So $\rho^{-1}(\Lambda_0^Y)$ has finite index in $G$, and it maps onto $\Lambda_0^Y\cong\Z^{2|Y|}=\Z^{2^{4m+1}}$.
\end{proof}

Theorem~\ref{thm:main} follows from Propositions~\ref{prop:soluble} and~\ref{prop:betti}.

\begin{remark}
We can see directly why the theorem of Bridson and Kochloukova does not apply to $G$. The quotient $H$ of $G$ is not nilpotent-by-abelian-by-finite. Indeed, let $J$ be a subgroup of finite index in $H$. Then $J$ contains $\ell_v$ for some $v\ne0$ and $s_1^k$ for some $k\ge1$. So $J'$ contains $\ell_w=[\ell_v,s_1^k]$, where $w=(t^k+1)v\ne0$. The functions in $B$ that vanish outside $\{\lambda:\lambda(w)=1\}$ form an infinite group, so $J$ contains such a function $f\ne0$. Then $J'$ contains $[f,\ell_w]=-2f=f$. Since $f^{\ell_w}=-f$, the group $J'$ contains a copy of the symmetric group of degree $3$, so it is not nilpotent.

On the other hand, $\vb(H)\le4$, because $H$ is an extension of a torsion group by $\Z^4$. So the quotient $H$ alone does not account for the large Betti numbers of $G$.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement asserts that there is a finite set of relators in the free group on eight generators, namely the presentation of Section~\ref{sec:G} with the relators that make the subspaces $W_n$ good written in an equivalent form, such that the group $G$ with this presentation has the following properties: it is finitely presented and soluble; the fifth term $G^{(5)}$ of its derived series is trivial; for every $m\ge1$ some subgroup of finite index maps onto $\Z^{2\cdot2^{4m}}$; for every $n\ge0$ some subgroup of finite index maps onto $\Z^n$; and no subgroup of $G$ maps onto a free group of rank at least two. The statement has no hypotheses. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It follows the same strategy as the proof given here but differs from it in several steps. For example, it uses finite fields instead of the rings $R/r^mR$, and permutations of integer coordinates instead of the lattice $\Z[\omega]$. The remark at the end of Section~\ref{sec:betti} and the comparison with the literature have not been formalized. The files are available at \url{https://coldharvest.io/run/71}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote an outline with the whole construction: the groups $Q$, $H$ and $G$, the four polynomials, the gluing lemma, the proof of solubility and the action on lattices.
\item GPT-6.3 Astra, given that outline, wrote and criticized the full proof in run 71 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item Claude Opus 5.6 (Anthropic) checked the steps of the proof and drafted the text of this paper from those sources. GPT-6.3 Astra checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proof.

\subsection*{Earlier work}
The earlier results on both parts of Problem 19.17 are discussed in the introduction. The conjecture that the answer to part~(b) is no was made by Bridson and Kochloukova~\cite{BK15}. Bridson and Kochloukova point out that no finitely presented group with infinite virtual first Betti number was known that is not large, and that it is difficult to construct finitely presented soluble groups that are not nilpotent-by-abelian-by-finite. They note that the examples of Robinson and Strebel~\cite{RS82} satisfy their conjecture. We found no earlier answer to Problem 19.17 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}